\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[left=1in,right=1in,top=.94in,bottom=.94in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tcolorbox}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdftitle={The ℓ1 Prefix Beck–Fiala Conjecture Is False},pdfauthor={Benjamin Cookson, Nisarg Shah}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newtcolorbox[auto counter,crefname={open question}{open questions},Crefname={Open Question}{Open Questions}]{openquestion}[1][]{
  title={Open Question~\thetcbcounter},
  colback=MidnightBlue!2!white,colframe=MidnightBlue!55!black,
  colbacktitle=MidnightBlue!7!white,coltitle=black,fonttitle=\bfseries,
  boxrule=.45pt,titlerule=.3pt,arc=1.5pt,
  left=9pt,right=9pt,top=5pt,bottom=5pt,toptitle=3pt,bottomtitle=3pt,
  before skip=9pt,after skip=9pt,#1
}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}
\newcommand{\R}{\mathbb R}
\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\vspace*{.4em}{\LARGE\@title\par}\vspace{.8em}{\large\normalfont\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{.5em}}
\makeatother
\title{The $\ell_1$ Prefix Beck--Fiala Conjecture Is False}
\author{Benjamin Cookson\\University of Toronto \and Nisarg Shah\\University of Toronto}
\begin{document}
\maketitle

\begin{abstract}
Bansal, Rohwedder, and Svensson conjectured that the discrepancy for the prefix Beck--Fiala problem with bounded $\ell_1$-norm is bounded by a constant: for any vectors $v^{(1)},\ldots,v^{(n)}$ of $\ell_1$-norm at most $1$, there are signs $\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}$ such that every prefix $\varepsilon_1v^{(1)}+\cdots+\varepsilon_kv^{(k)}$ has $\ell_\infty$-norm bounded by a constant. We disprove this $\ell_1$ prefix Beck--Fiala conjecture: for every power of two $s$ and every $\eta>0$, there are vectors of sparsity at most $s$ for which every choice of signs gives a prefix of $\ell_\infty$-norm at least $(1-\eta)s$. Kintali ruled out a different bound, the $O(\sqrt s)$ prefix analogue of the Beck--Fiala conjecture for vectors with at most $s$ nonzero entries in $[-1,1]$; for such vectors, the $\ell_1$ conjecture predicts only $O(s)$. Its special case for vectors of sparsity two remains open.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} This result was generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}
In the prefix Beck--Fiala problem~\citep{BRS24}, given any set of vectors $v^{(1)},v^{(2)},\ldots,v^{(n)}\in\R^m$ of bounded $\ell_1$-norm $\|v^{(j)}\|_1\le1$, we wish to find signs $\varepsilon_1,\varepsilon_2,\ldots,\varepsilon_n\in\{-1,1\}$ satisfying for every prefix $k=1,2,\ldots,n$ that
\[
\|\varepsilon_1v^{(1)}+\varepsilon_2v^{(2)}+\cdots+\varepsilon_kv^{(k)}\|_\infty\le C.
\]
The discrepancy for the prefix Beck--Fiala problem is the smallest $C$ for which such signs exist for all such vectors; a priori, it may depend on $n$ and $m$. Without prefixes, \citet{BF81} showed that $C=2$ suffices. With prefixes, \citet{Ban12} showed that $C=O(\sqrt{\log n})$ suffices, and more generally that $O(\sqrt{\log(mn)})$ suffices for the prefix Koml\'os problem, in which only $\|v^{(j)}\|_2\le1$ is assumed. \citet{BRS24} note that the discrepancy for these and other prefix discrepancy problems has been conjectured to be $O(1)$~\citep{Spe86,Ban12,BJMSS22}.\footnote{For the prefix Koml\'os problem, a constant bound is stated as an open problem by \citet{BJMSS22}.} Through their reduction from flow time scheduling on unrelated machines, a constant bound would give tight integrality gaps for both max flow time and total flow time. They highlight the following conjecture, which we call the $\ell_1$ prefix Beck--Fiala conjecture.

\begin{conjecture}[$\ell_1$ prefix Beck--Fiala conjecture~\citep{BRS24}]\label{conj:prefix}
The discrepancy for the prefix Beck--Fiala problem is bounded by a constant.
\end{conjecture}

\begin{theorem}\label{thm:main}
\Cref{conj:prefix} is false. Specifically, for every power of two $s\ge1$ and every $\eta>0$, there are vectors $v^{(1)},\ldots,v^{(n)}\in\R^m$ with $\|v^{(j)}\|_1\le1$, each of sparsity at most $s$, such that for all signs $\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}$ some prefix $k$ satisfies $\|\varepsilon_1v^{(1)}+\cdots+\varepsilon_kv^{(k)}\|_\infty\ge(1-\eta)s$.
\end{theorem}

The vectors have rational entries. For every positive integer $s$, taking the largest power of two at most $s$ shows that the discrepancy for vectors of sparsity at most $s$ is at least $s/2$. The lower bound remains linear in $s$ for vectors with nonnegative entries, and when each sign may be replaced by any real multiplier of absolute value at least one, even if every vector has $\ell_1$-norm exactly one (\Cref{sec:variants}). As a function of the number of vectors, for every sufficiently large $n$ we obtain $n$ vectors in $\R^n$ whose discrepancy is $\Omega((\log\log n)^\gamma)$, where $\gamma\approx0.19681$ is defined in \Cref{sec:length} and logarithms are to base two (\Cref{cor:length}).

\paragraph{Two prefix versions of Beck--Fiala.} The name prefix Beck--Fiala is used for two different questions. In the Beck--Fiala setting, every vector has at most $t$ nonzero entries, each in $[-1,1]$, and the discrepancy is at most $2t$~\citep{BF81}. \citet{BF81} conjectured $O(\sqrt t)$ for vectors with entries in $\{0,1\}$, and this Beck--Fiala conjecture is often stated for entries in $[-1,1]$. \citet{GFL26} recently proved it, even for entries in $[-1,1]$, through a constant bound for the Koml\'os problem; see also \citet{KL26}. For prefixes in this setting, \citet{BJMSS22} ask whether $O(t)$ holds, and note that a constant bound for the prefix Koml\'os problem would give $O(\sqrt t)$. \citet{Kin26} ruled out this $O(\sqrt t)$ prefix analogue of the Beck--Fiala conjecture with vectors whose entries lie in $\{0,1\}$ and whose prefix discrepancy is at least $t/4$ whenever $t$ is a power of two. \Cref{conj:prefix} instead concerns the setting of \citet{BRS24}, in which the vectors only satisfy $\|v^{(j)}\|_1\le1$; it is the prefix analogue of the theorem of \citet{BF81}, which gives $C=2$ in this setting. For vectors with at most $t$ nonzero entries in $[-1,1]$, scaling by $1/t$ shows that \Cref{conj:prefix} would give $O(t)$, so Kintali's lower bound is consistent with it. The vectors in \Cref{thm:main} have entries in $[-1,1]$ and sparsity at most $s$, so they also rule out an $O(\sqrt s)$ prefix bound for real entries, though not for entries in $\{0,1\}$. Their lower bound of $(1-\eta)s$ is consistent with the $O(t)$ bound asked about by \citet{BJMSS22}.

Since $\|v\|_2\le\|v\|_1$, \Cref{thm:main} also shows that the discrepancy for the prefix Koml\'os problem is not bounded by a constant, which \citet{Kin26} proved earlier. \citet{BRS24} also highlight the special case of sparsity two.

\begin{conjecture}[\citet{BRS24}]\label{conj:two}
The discrepancy for the prefix Beck--Fiala problem where each vector $v^{(i)}$ has sparsity $2$ is bounded by a constant.
\end{conjecture}

For vectors of sparsity at most two, \Cref{thm:main} gives a lower bound arbitrarily close to $2$, and \Cref{conj:two} remains open.

\subsection{Techniques}\label{sec:techniques}
\paragraph{Kintali's construction under $\ell_1$-normalization.} \citet{Kin26} places copies of a sequence of vectors inside a nested sequence on pairs of coordinates. Each entry $u$ of a vector is replaced either by $(u,u)$ or by $(u,-u)$ on a pair. Each iteration doubles the guaranteed lower bound and multiplies the $\ell_2$-norm of every vector by $\sqrt2$, which gives unbounded discrepancy for the prefix Koml\'os problem. Since each iteration also doubles the $\ell_1$-norm, normalizing the vectors in $\ell_1$ leaves the same lower bound at every iteration.

\paragraph{Two asymmetric maps.} We instead use the maps $u\mapsto(u,0)$ and $u\mapsto(\lambda u,-u)/(1+\lambda)$, where $\lambda>0$. Both preserve the $\ell_1$-norm. The second map changes the second coordinate of a pair while keeping the weighted sum $x+\lambda y$ of the pair $(x,y)$ fixed. A large weighted sum limits how far the second coordinate can move while both coordinates stay bounded. Combining a sequence that forces a radius $\alpha$ with one that forces a radius $\beta$ in this way forces radius $\alpha/(1+\lambda)+2\lambda\beta/(1+\lambda)^2$ (\Cref{lem:combine}).

\paragraph{Iterating at fixed sparsity.} The first map preserves sparsity, and only the vectors of the second sequence double their sparsity. We therefore keep the second sequence fixed and repeatedly feed the result back in as the first sequence. The forced radius then approaches $2\beta/(1+\lambda)$ while the sparsity doubles only once. Each doubling of the sparsity thus nearly doubles the radius (\Cref{lem:double}).

\subsection{Our Contributions}\label{sec:contributions}
\Cref{thm:main} disproves the $\ell_1$ prefix Beck--Fiala conjecture (\Cref{conj:prefix}) of \citet{BRS24}. Its vectors also rule out the $O(\sqrt s)$ prefix analogue of the Beck--Fiala conjecture for real entries, which \citet{Kin26} ruled out for entries in $\{0,1\}$; after scaling to $\ell_1$-norm at most one, his lower bound for these vectors is a constant. Since vectors of $\ell_1$-norm at most one also have $\ell_2$-norm at most one, it also gives the result of \citet{Kin26} that the discrepancy for the prefix Koml\'os problem is not bounded by a constant. For the prefix Koml\'os problem with vectors of sparsity at most $s$, where $s$ is a power of two, it improves his lower bound of $\sqrt s/2$ to $(1-\eta)s$. The closest prior work is \citet{Kin26}, whose framework we follow: the notion of forcing a radius under arbitrary translations of the prefix path, and the nested sequence that fixes one large quantity at each depth before running a block for every tuple of coordinates. The new ingredients are the two asymmetric maps that preserve the $\ell_1$-norm, with the weighted sum $x+\lambda y$ of a pair in place of the sum of its coordinates, and the iteration with a fixed second sequence in \Cref{lem:double}. The splitting into positive and negative parts for nonnegative vectors (\Cref{prop:nonnegative}) and the length recursion in \Cref{cor:length} are as in \citet{Kin26}.

\subsection{Related Work}\label{sec:related}
\paragraph{Prefix discrepancy.} Prefix discrepancy is also known as the signed series problem~\citep{BJMSS22}. \citet{Spe77} introduced the prefix Koml\'os problem and showed a bound that depends only on the dimension $m$, which \citet{BG81} improved to $O(m)$; their bound holds in any norm for vectors bounded in that norm. \citet{BJMSS22} obtain $O(\sqrt{\log m+\log\log n})$ with high probability in a smoothed setting, in which the vectors are perturbed by small independent random noise, and study a generalization in which the prefixes are replaced by the paths in a directed acyclic graph.

\paragraph{Sparsity two.} In the reduction of \citet{BRS24} from flow time scheduling, every vector has sparsity two. They note that the prefix discrepancy of such vectors is bounded by a constant when the entries lie in $\{0,1\}$, via the two-permutation problem, and when they lie in $\{-1,0,1\}$, which they credit to Sahil Singla (personal communication) and which follows an approach of \citet{Spe94}. They also show, via a maker--breaker game, that this approach is unlikely to extend to vectors of sparsity two with general entries. \citet{Rei23} gives vectors of sparsity two with entries of absolute value at most one whose prefix discrepancy approaches $2$; after scaling to $\ell_1$-norm at most one, this lower bound approaches $1$.

\paragraph{The prefix Koml\'os problem.} \citet{Kin26} shows that, for infinitely many $m$, vectors in $\R^m$ of $\ell_2$-norm at most one can have prefix discrepancy at least $\frac12\sqrt{1+\log m}$, and that $n\times n$ instances can have prefix discrepancy $\Omega(\sqrt{\log\log n})$. His vectors have entries in $\{-1,0,1\}$ before normalization and exactly $s$ nonzero entries each. Without normalization, they have prefix discrepancy at least $s/2$. For the normalized vectors of his main construction, whose prefix discrepancy is at least $\frac12\sqrt{1+\log m}$, ordinary discrepancy and prefix discrepancy under the best reordering of the vectors tend to zero.

\section{Forcing a Radius}\label{sec:combine}
We will place copies of one sequence of vectors inside another. Earlier vectors may have moved the starting point of any given copy, so we follow \citet{Kin26} in allowing arbitrary translations of the prefix path. For \Cref{thm:main}, let $E=\{-1,1\}$. The argument also works for $E=\{c\in\R:|c|\ge1\}$, which we use in \Cref{sec:variants}. We fix the same $E$ throughout a construction.

We say that a sequence of vectors $v^{(1)},\ldots,v^{(n)}\in\R^m$ \emph{forces radius $a$} if for every choice of multipliers $c_1,\ldots,c_n\in E$ and every initial point $w\in\R^m$, some prefix $k\in\{0,1,\ldots,n\}$, possibly empty, satisfies $\|w+c_1v^{(1)}+\cdots+c_kv^{(k)}\|_\infty\ge a$. Equivalently, for every choice of multipliers, some coordinate has range at least $2a$ over the $n+1$ prefix sums. Indeed, translating each coordinate by the negative midpoint of its range minimizes its maximum absolute value, which is then half the range. For $E=\{-1,1\}$ and $a>0$, taking $w=0$ shows that for all signs $\varepsilon_1,\ldots,\varepsilon_n$, some prefix $k\ge1$ satisfies $\|\varepsilon_1v^{(1)}+\cdots+\varepsilon_kv^{(k)}\|_\infty\ge a$.

\begin{lemma}\label{lem:combine}
Let $A=(A^{(1)},\ldots,A^{(n_A)})$ be a sequence of vectors in $\R^{m_A}$ and $B=(B^{(1)},\ldots,B^{(n_B)})$ a sequence of vectors in $\R^{m_B}$. Suppose that $A$ and $B$ force radii $\alpha$ and $\beta$, respectively, and that their vectors have sparsity at most $s_A$ and $s_B$, respectively. For every positive rational $\lambda$, there is a finite sequence $F$ of vectors of sparsity at most $\max\{s_A,2s_B\}$ forcing radius
\begin{equation}\label{eq:radius}
\frac{\alpha}{1+\lambda}+\frac{2\lambda\beta}{(1+\lambda)^2}.
\end{equation}
Every vector of $F$ has the same $\ell_1$-norm as a vector of $A$ or $B$. If the vectors of $A$ and $B$ have rational entries, so do the vectors of $F$.
\end{lemma}

\begin{proof}
We first describe the two kinds of vectors. We then order them so that a large weighted sum forced by $A$ persists throughout the variation forced by $B$. Write $B^{(j)}_\ell$ for the $\ell$th coordinate of $B^{(j)}$.

\paragraph{The vectors.} For each $\ell\in[m_B]$ and $r\in[m_A]$, create a pair of coordinates $(x_{\ell r},y_{\ell r})$. We call $\ell$ the depth of the pair. For $j\in[n_A]$, the vector $O_{\ell j}$ places $A^{(j)}$ on the $m_A$ coordinates $x_{\ell 1},\ldots,x_{\ell m_A}$ and is zero elsewhere.

For each tuple $\rho=(r_1,\ldots,r_{m_B})\in[m_A]^{m_B}$, construct a block $D_\rho$ of $n_B$ vectors. Its $j$th vector places $(\lambda B^{(j)}_\ell,-B^{(j)}_\ell)/(1+\lambda)$ on the pair $(x_{\ell r_\ell},y_{\ell r_\ell})$ for each $\ell\in[m_B]$, and is zero elsewhere. These $m_B$ pairs are distinct. Thus each nonzero entry of $B^{(j)}$ gives two nonzero entries whose absolute values sum to the absolute value of that entry. This proves all the claims about the vectors.

\paragraph{The order.} We use the nested sequence of blocks of \citet{Kin26}. Let $W_{m_B+1}$ be the concatenation of all blocks $D_\rho$ in lexicographic order of $\rho$. For $\ell=m_B,m_B-1,\ldots,1$, form $W_\ell$ by inserting a copy of $W_{\ell+1}$ into every gap of the sequence $O_{\ell 1},\ldots,O_{\ell n_A}$, including both ends. Thus
\[
W_\ell=W_{\ell+1}\,\bigl(O_{\ell 1}\,W_{\ell+1}\bigr)\,\cdots\,\bigl(O_{\ell n_A}\,W_{\ell+1}\bigr).
\]
Take $F=W_1$. This fixes the entire sequence before the multipliers are chosen. For example, if $A=B=(1)$ and $\lambda=1/3$, the three vectors of $F$ are $(1/4,-3/4)$, $(1,0)$, and $(1/4,-3/4)$. Each occurrence of a vector receives its own multiplier, even when the same vector occurs repeatedly.

\paragraph{Finding the block.} Fix any multipliers and initial point. Write $x_{\ell r}$ and $y_{\ell r}$ also for the evolving coordinate values, and let $h_{\ell r}=x_{\ell r}+\lambda y_{\ell r}$. Each vector in every block $D_\rho$ preserves every $h_{\ell r}$, since $\lambda u+\lambda(-u)=0$.

Consider any occurrence of $W_\ell$ with $\ell\le m_B$. Only its $n_A$ vectors $O_{\ell j}$ change the vector $(h_{\ell r})_{r\in[m_A]}$. Consequently, the values of this vector at the starts of the $n_A+1$ copies of $W_{\ell+1}$ form a translated prefix path of $A$, and it is constant throughout each copy. Since $A$ forces radius $\alpha$, there are a copy and a coordinate $r_\ell$ such that $|h_{\ell r_\ell}|\ge\alpha$ throughout that copy.

Starting with $W_1$, we repeat this selection inside the chosen copy at each depth. Previously selected weighted sums stay fixed. We obtain a single occurrence of $W_{m_B+1}$ and a tuple $\rho=(r_1,\ldots,r_{m_B})$ such that $|h_{\ell r_\ell}|\ge\alpha$ for every $\ell$ throughout that occurrence. Since $W_{m_B+1}$ contains the block of every tuple, it contains $D_\rho$.

\paragraph{Bounding the radius.} During $D_\rho$, the vector $(y_{\ell r_\ell})_{\ell\in[m_B]}$ follows a translated prefix path of $B$ scaled by $-1/(1+\lambda)$. Including the start of the block, some selected $y$-coordinate therefore has range at least $2\beta/(1+\lambda)$. Write $x,y$ for that pair. Its weighted sum $h=x+\lambda y$ is fixed with $|h|\ge\alpha$. We may negate both coordinates for this calculation so that $h\ge\alpha$.

Let $C$ be the largest absolute value of a coordinate on the entire path. Since $x\le C$, we have $y=(h-x)/\lambda\ge(\alpha-C)/\lambda$. Together with $y\le C$, this yields
\[
\frac{2\beta}{1+\lambda}\le \max_{D_\rho}y-\min_{D_\rho}y\le C-\frac{\alpha-C}{\lambda}
\quad\Longrightarrow\quad
C\ge \frac{\alpha}{1+\lambda}+\frac{2\lambda\beta}{(1+\lambda)^2}.
\]
This holds for every initial point and every choice of multipliers.
\end{proof}

\section{A Linear Lower Bound in the Sparsity}\label{sec:linear}
For a direct disproof of \Cref{conj:prefix}, take $A=B$ and $\lambda=1/3$ in \Cref{lem:combine}. If $A$ forces radius $\alpha$, then \Cref{eq:radius} gives a new radius of $3\alpha/4+3\alpha/8=9\alpha/8$ without increasing the $\ell_1$-norm of any vector. Starting from the single scalar $1$, which forces radius $1/2$, iterating gives unbounded discrepancy.

This argument doubles the sparsity bound each time the radius grows by a factor of $9/8$. To obtain \Cref{thm:main}, we instead nearly double the radius each time we double the sparsity bound. We do so by keeping the second input fixed while repeatedly updating the first.

\begin{lemma}\label{lem:double}
Suppose that a sequence $B$ of vectors with rational entries and sparsity at most $s$ forces radius $\beta>0$. For every $0<\delta<1$, there is a sequence of vectors with rational entries and sparsity at most $2s$ forcing radius at least $2(1-\delta)\beta$. Every vector of the new sequence has the $\ell_1$-norm of some vector of $B$.
\end{lemma}

\begin{proof}
Set $A_0=B$. For a fixed positive rational $\lambda$, obtain $A_{i+1}$ from \Cref{lem:combine} with inputs $A_i$ and $B$. By induction, the vectors of every $A_i$ have sparsity at most $2s$, since only the sparsity of the second input is doubled. The claims about rational entries and $\ell_1$-norms follow by the same induction. Starting at $\alpha_0=\beta$, the guaranteed radii satisfy
\[
\alpha_{i+1}=\frac{\alpha_i}{1+\lambda}+\frac{2\lambda\beta}{(1+\lambda)^2},
\qquad
\alpha_i=\frac{2\beta}{1+\lambda}+\left(\beta-\frac{2\beta}{1+\lambda}\right)(1+\lambda)^{-i}.
\]
Choose $\lambda$ such that $1/(1+\lambda)>1-\delta$. The limit $2\beta/(1+\lambda)$ of $\alpha_i$ then exceeds $2(1-\delta)\beta$, so finitely many iterations suffice.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
Let $E=\{-1,1\}$ and write $s=2^t$. We first construct a sequence of scalars forcing radius arbitrarily close to one. Fix a rational $0<\gamma<1$ and repeat the pair $1,1-\gamma$ a total of $L>2/\gamma$ times. If two consecutive signs agree, the prefix sums immediately before and after those two steps differ by $2-\gamma$ in absolute value. Otherwise, the signs alternate, and the full sum has absolute value $L\gamma>2$. Either way, the range is at least $2-\gamma$, so the sequence forces radius $1-\gamma/2$. This is the alternating-weight argument of \citet{Rei23}.

Apply \Cref{lem:double} $t$ times. The resulting vectors have rational entries, sparsity at most $2^t$, and $\ell_1$-norm at most one, and they force radius at least $(1-\gamma/2)(1-\delta)^t2^t$. Choosing $\gamma$ and $\delta$ sufficiently small and taking $w=0$ proves the theorem.
\end{proof}

\section{Variants}\label{sec:variants}
\begin{proposition}\label{prop:nonnegative}
For every power of two $s\ge1$ and every $\eta>0$, there are vectors $v^{(1)},\ldots,v^{(n)}$ with nonnegative rational entries, $\|v^{(j)}\|_1\le1$, and sparsity at most $s$, such that for all signs $\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}$ some prefix $k$ satisfies $\|\varepsilon_1v^{(1)}+\cdots+\varepsilon_kv^{(k)}\|_\infty\ge(1-\eta)s/2$.
\end{proposition}

\begin{proof}
Take the vectors of \Cref{thm:main}. As in \citet{Kin26}, replace each coordinate by two coordinates holding its positive and negative parts. This preserves sparsity, $\ell_1$-norms, and rationality. For any signs and any prefix, each coordinate of the original prefix sum is the difference of the corresponding two new coordinates, so one of them has absolute value at least half of it.
\end{proof}

\begin{proposition}\label{prop:multipliers}
For every power of two $s\ge1$ and every $\eta>0$, there are vectors $v^{(1)},\ldots,v^{(n)}$ with rational entries, $\|v^{(j)}\|_1=1$, and sparsity at most $s$, such that for all real multipliers $c_1,\ldots,c_n$ with $|c_j|\ge1$ for every $j$, some prefix $k$ satisfies $\|c_1v^{(1)}+\cdots+c_kv^{(k)}\|_\infty\ge(1-\eta)s/2$.
\end{proposition}

\begin{proof}
Let $E=\{c\in\R:|c|\ge1\}$. The single scalar $1$ forces radius $1/2$, since every multiplier moves the prefix path by at least one. Applying \Cref{lem:double} $t$ times to it, where $s=2^t$, gives vectors with rational entries and sparsity at most $s$ forcing radius at least $(1-\delta)^t2^t/2$, and every vector has $\ell_1$-norm exactly one. Choosing $\delta$ sufficiently small and taking $w=0$ proves the proposition.
\end{proof}

\section{A Lower Bound in Terms of the Number of Vectors}\label{sec:length}
The construction uses very long sequences. We quantify the lower bound as a function of their length by applying \Cref{lem:combine} along an unbalanced binary tree. All logarithms in this section are to base two.

For $1/2<\theta<1$, write $\phi(\theta)=2\theta(1-\theta)$. Then $\theta+\phi(\theta)>1$, since $\theta+\phi(\theta)-1=(2\theta-1)(1-\theta)$, and $\theta^2+\phi(\theta)^2<1$, since $4\theta^2(1-\theta)\le16/27<1+\theta$. As $p\mapsto\theta^p+\phi(\theta)^p$ is decreasing, there is a unique $p(\theta)\in(1,2)$ with $\theta^{p(\theta)}+\phi(\theta)^{p(\theta)}=1$. The function $p$ is continuous and tends to $1$ at both endpoints. Indeed, for every fixed $p>1$, $\theta^p+\phi(\theta)^p\to2^{1-p}<1$ as $\theta\to1/2$, and $\phi(\theta)^p/(1-\theta)\to0$ as $\theta\to1$ while $1-\theta^p\ge1-\theta$. Hence
\[
p_*=\max_{1/2<\theta<1}p(\theta)\qquad\text{and}\qquad\gamma=1-\frac1{p_*}
\]
are well defined. Numerically, $p_*\approx1.24503$ and $\gamma\approx0.19681$.

\begin{corollary}\label{cor:length}
There is a constant $\kappa>0$ such that, for every sufficiently large $n$, there are vectors $v^{(1)},\ldots,v^{(n)}\in\R^n$ with rational entries and $\|v^{(j)}\|_1=1$ such that for all signs $\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}$ some prefix $k$ satisfies $\|\varepsilon_1v^{(1)}+\cdots+\varepsilon_kv^{(k)}\|_\infty\ge\kappa(\log\log n)^\gamma$.
\end{corollary}

\begin{proof}
Let $E=\{-1,1\}$. Consider a finite binary tree in which every leaf holds the single scalar $1$, and every internal node holds the sequence obtained from \Cref{lem:combine} with its left child as $A$, its right child as $B$, and some positive rational parameter $\lambda$. Every vector then has $\ell_1$-norm one. By \Cref{lem:combine}, the node forces radius $\theta\alpha+\phi(\theta)\beta$, where $\theta=1/(1+\lambda)$ and $\alpha$ and $\beta$ are the radii forced by its children. As in \citet{Kin26}, its dimension and length are
\[
m=2m_Am_B,\qquad n+1=(1+n_Bm_A^{m_B})(n_A+1)^{m_B},
\]
which do not depend on the parameters. Indeed, the innermost word contains $m_A^{m_B}$ blocks of $n_B$ vectors each, and each of the $m_B$ nesting steps multiplies the current length plus one by $n_A+1$. Hence a tree with $q$ leaves gives dimension $2^{q-1}$. Moreover, $\log(n+1)\le m$ at every node. This holds at a leaf, and by induction
\[
\log(n+1)\le\log(n_B+1)+m_B\log m_A+m_B\log(n_A+1)\le m_B(1+\log m_A+m_A)\le2m_Am_B,
\]
using $1+n_Bm_A^{m_B}\le(n_B+1)m_A^{m_B}$ and $\log m_A\le m_A-1$.

Fix a maximizer $\theta$ of $p$, and put $\mu=\min\{\theta,\phi(\theta)\}$. For $0<\delta<1$, give the root weight one, and give the left and right children of a node of weight $\omega$ weights $\theta\omega$ and $\phi(\theta)\omega$. Stop each branch as soon as its weight is at most $\delta$. Since $\theta,\phi(\theta)<1$, the tree is finite, and every leaf weight satisfies $\mu\delta<\omega\le\delta$. Since $\theta^{p_*}+\phi(\theta)^{p_*}=1$, the leaf weights satisfy $\sum\omega^{p_*}=1$, so the tree has at most $(\mu\delta)^{-p_*}$ leaves. Since the single scalar $1$ forces radius $1/2$, the recursive radius formula with every parameter equal to $1/\theta-1$ gives
\[
\frac12\sum\omega\ge\frac12\delta^{1-p_*}\sum\omega^{p_*}=\frac12\delta^{1-p_*}.
\]
This formula is continuous in the finitely many parameters, so rational parameters close to $1/\theta-1$ give radius at least $\frac14\delta^{1-p_*}$.

Given $N$, let $L=\lfloor1+\log\log(N+1)\rfloor$ and $\delta=\mu^{-1}L^{-1/p_*}$, which is less than one for sufficiently large $N$. The tree has at most $(\mu\delta)^{-p_*}=L$ leaves, so its sequence has dimension $m\le2^{L-1}\le\log(N+1)$ and length $n\le N$, since $\log(n+1)\le m$. It forces radius at least $\frac14\delta^{1-p_*}=\frac14\mu^{p_*-1}L^\gamma\ge\frac14\mu^{p_*-1}(\log\log N)^\gamma$, since $(p_*-1)/p_*=\gamma$. Append $N-n$ copies of a unit coordinate vector and pad all vectors with zero coordinates to dimension $N$. Taking $w=0$, the prefixes of the original sequence give the claimed bound with $\kappa=\frac14\mu^{p_*-1}$.
\end{proof}

\section{Open Questions}\label{sec:open}
\Cref{thm:main} leaves open the special case of sparsity two, which suffices for the application of \citet{BRS24} to flow time scheduling.

\begin{openquestion}
Is the discrepancy for the prefix Beck--Fiala problem where each vector has sparsity $2$ bounded by a constant?
\end{openquestion}

As a function of the number $n$ of vectors, the discrepancy for the prefix Beck--Fiala problem is $\Omega((\log\log n)^\gamma)$ with $\gamma\approx0.19681$ by \Cref{cor:length}, and $O(\sqrt{\log n})$ by \citet{Ban12}.

\begin{openquestion}
What is the growth rate of the discrepancy for the prefix Beck--Fiala problem as a function of the number $n$ of vectors?
\end{openquestion}

\bibliography{prefix-discrepancy}
\end{document}